\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[hcentering,width=150mm,height=233mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{deep}{HTML}{123F59}
\definecolor{citegreen}{HTML}{005C5A}
\hypersetup{pdftitle={Rational returns and Frobenius equations under a weighted p-curvature hypothesis},pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XLIII},colorlinks=true,citecolor=citegreen,urlcolor=citegreen,linkcolor=deep}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}

\newcommand{\FF}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Good}{\mathcal P}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Res}{Res}
\begin{document}
\title[Two criteria for algebraic solutions]{Rational returns and Frobenius equations\\
under a weighted $p$-curvature hypothesis}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the forty-third paper in the series \emph{Complex Geometry of Integers}.}
\subjclass[2020]{12H05, 14F10, 11G99}
\keywords{$p$-curvature, algebraic solutions, Frobenius modules, heights, horizontal sections}
\begin{abstract}
Let a rational differential system over a number field have zero $p$-curvature at all places above primes outside a set with finite sum of $(\log p)/p$. We give two criteria for algebraicity in arbitrary rank. The first counts the points of a finite field at which a rational solution matrix returns to the identity, with a penalty for its degree. A transcendental entry forces the normalized count to be $O(p^{-1/2})$. The second minimizes the height of a rational horizontal basis subject to a prime-to-$p$ condition on its Frobenius splitting field. In the transcendental case the minimum has order $p^2$ at every sufficiently large good prime. In the algebraic case it is $O(p)$ along infinitely many primes. Whether the weighted hypothesis alone supplies the additional witnesses remains open in this argument.
\end{abstract}
\maketitle

\section{Two tests for algebraicity}
Consider the equation
\[
  2(1+x)y'=y,\qquad y(0)=1,\qquad y=\sqrt{1+x}.
\]
Over $\FF_{25}$ the rational solution $H=(1+x)^{-12}$ returns to its
initial value $1$ at exactly $12$ of the $24$ ordinary affine points.
Indeed $-24\equiv1\pmod 5$, and $H(a)=1$ precisely when $1+a$ is a
nonzero square. The first test divides the return count by the field
size plus the degree of the rational function. This gives the lower bound
\[
 R_5\ge\frac{12}{25+12}=\frac{12}{37}.
\]
For any odd prime $p$ and $Q=p^n$ with $n\ge2$, the same calculation
with $H=(1+x)^{(1-Q)/2}$ gives $(Q-1)/2$ returns and degree $(Q-1)/2$.
Thus $R_p\ge (Q-1)/(3Q-1)$ for every such $Q$, so $R_p\ge1/3$
by letting $n$ grow.

The second test asks how small the degree of a rational solution $Z$
can be when the equation $B=ZB^p$ has splitting field of degree prime to
$p$. Here $Z=(1+x)^{(1-p)/2}$ works with $B=\sqrt{1+x}$.
All nonzero solutions are $\FF_p^\times$-multiples of $B$.
The splitting field has degree two because $1+x$ has a simple zero.
Hence $\mu_p\le(p-1)/2$, in particular $\mu_5\le2$.

\smallskip
A system of zero $p$-curvature admits a rational horizontal basis of degree $O(p)$. The freedom to multiply on the right by a matrix of $p$th powers makes such a basis highly nonunique. We use this freedom in two ways. We can ask the matrix to take the value $I$ at many points, or we can ask a finite Galois group attached to the matrix to have order prime to $p$. In both cases the degree cost matters.

Let $K$ be a number field. Fix
\[
 qY'=AY,\qquad q\in K[x],\quad A\in M_s(K[x]),\quad
 s\ge1,\quad q(0)\ne0,\quad Y(0)=I_s .
\]
A translation puts any ordinary rational point at zero. We call the system algebraic if every entry of $Y$ is algebraic over $K(x)$. Equivalently, a fundamental matrix exists over a finite extension of $\overline K(x)$. Indeed one may compare bases at a common ordinary point over the algebraic closure, or use a local Puiseux expansion at zero. The ratio to the normalized solution is constant and the finitely many coefficients needed for an algebraic relation lie in a number field.

Discard finitely many rational primes to fix a model with good reduction and $q(0)\ne0$. For $v\mid p$ write $\nabla=\partial_x-A/q$ in the reduction. Since $\partial_x^p=0$, the curvature in this direction is $\nabla^p$. Let $\Good$ consist of the remaining primes at which it vanishes at \emph{every} $v\mid p$. Our standing hypothesis is
\begin{equation*}\tag{W$_0$}\label{weight}
 \sum_{p\notin\Good}\frac{\log p}{p}<\infty .
\end{equation*}
We refer to $p\in\Good$ as good. The question whether \eqref{weight} alone implies algebraicity will be denoted by W.

For each good $p$ allow a choice of one place $v\mid p$ and embed its residue field in $k=\overline{\FF}_p$. For a matrix over $k(x)$ let $h$ be the largest degree of a numerator or denominator of a reduced entry, with $h(0)=0$. A rational horizontal basis is a matrix $H\in\GL_s(k(x))$ satisfying $qH'=AH$. For $Q=p^n$, $n\ge2$, set
\[
 r_Q(H)=\#\{a\in\FF_Q:q(a)\ne0,\ H\text{ is defined at }a,\ H(a)=I_s\},
 \qquad R_p=\sup_{v,Q,H}\frac{r_Q(H)}{Q+h(H)} .
\]
The coefficients of $H$ may lie outside $\FF_Q$.

For a rational horizontal basis $Z$ consider the Frobenius equation
\begin{equation}\label{Frob}
 B=ZB^{[p]},\qquad B\in\GL_s(\overline{k(x)}).
\end{equation}
Brackets denote entrywise powers. Its splitting field $k(x,B)$ is independent of the solution basis. Write $d(Z)=[k(x,B):k(x)]$ and put
\[
 \mu_p=\min_{v,Z}\{h(Z):p\nmid d(Z)\}.
\]
The minimum is finite by Lemma~\ref{easy}. All heights refer to the given frame.

\begin{theorem}\label{main}
Under \eqref{weight}, the following conditions are equivalent.
\begin{enumerate}
\item[\rm (i)] The system is algebraic.
\item[\rm (ii)] The quantities $\sqrt p\,R_p$ are unbounded on $\Good$.
\item[\rm (iii)] Along an unbounded sequence in $\Good$, $\mu_p=o(p^2)$.
\item[\rm (iv)] There is a constant $C$ such that $\mu_p\le Cp$ for infinitely many $p\in\Good$.
\end{enumerate}
In case \textup{(i)}, $R_p$ is bounded below by a positive constant for all sufficiently large good $p$. If an entry of $Y$ is transcendental, then
\[
 R_p\ll p^{-1/2},\qquad \mu_p\asymp p^2
\]
for all sufficiently large good $p$. The constants may depend on the fixed system.
\end{theorem}

The witnesses in (ii)--(iv) have no density requirement. The use of all places in \eqref{weight} is essential to the proof. It gives rational local exponents and it allows us to apply Bost's rank-one result on a fixed finite cover. The elementary bounds $R_p\ge1/(p+1)$ and $\mu_p\ll p^2$ fall short of both tests. In particular, Theorem~\ref{main} leaves W open.

\subsection*{Relation to earlier work}
Bost's algebraicity theorem for a solvable identity component applies with exactly the weight in \eqref{weight} \cite[Theorem 2.9 and \S3.4, p.~189]{Bost}. We use only its multiplicative group case. The rationality of local exponents belongs to the theory of globally nilpotent connections developed by Katz \cite{Katz}. We give the local argument to keep track of the exceptional primes. Equation~\eqref{Frob} is the standard fixed-vector equation of a Frobenius module \cite[\S3]{AM}. Here we vary its matrix among horizontal bases of a fixed differential system. The additional step is to recover a bounded family of horizontal projections in characteristic zero from covers whose degrees may tend to infinity.

\section{Rational bases and the two degree costs}
On a smooth complete curve write $D_U$ for the least effective divisor bounding the poles of all entries of $U$, and write $\Delta(U)=\deg D_U$. For a scalar function this degree is its height on the curve. On the projective line,
\[
 h(U)\le\Delta(U)\le s^2 h(U),\qquad
 D_{U^{-1}}\le(\det U)+sD_U
\]
for an invertible $s$ by $s$ matrix. The second bound follows from cofactors and holds on any smooth complete curve. In particular $\Delta(U^{-1})\le s\Delta(U)$. On the line we also have $\Delta(U^{-1})\le s^2h(U)$ directly. Multiply every cofactor and the determinant by the product of all entry denominators. The resulting polynomials have degree at most $s^2h(U)$ and a single denominator suffices, including the pole contribution at infinity.

\begin{lemma}\label{easy}
For each sufficiently large good prime there is a horizontal basis $U$ with $h(U)\ll p$. We have $R_p\ge1/(p+1)$ and $\mu_p\ll p^2$.
\end{lemma}
\begin{proof}
Apply $\nabla$ to columns and take
\[
 U=\sum_{j=0}^{p-1}\frac{(-x)^j}{j!}\nabla^j(I_s).
\]
Adjacent terms cancel after differentiation by $\nabla$, and the last term vanishes by zero $p$-curvature. At zero the sum is $I_s$. Clearing $q^{p-1}$ gives degrees $O(p)$ by induction. The choice $Z=U(U^{[p]})^{-1}$ gives the rational solution $B=U$ of \eqref{Frob}, at cost $O(p^2)$.

For fixed $p$ and growing $Q$, interpolate a polynomial matrix $C$ of degree $<Q$ so that $C(a)^{[p]}=U(a)^{-1}$ at all points of $\FF_Q$ outside the zeros of $q$ and the poles of $U,U^{-1}$. Then $UC^{[p]}$ returns at $Q-O(p)$ points and has height at most $p(Q-1)+O(p)$. Let $Q$ tend to infinity.
\end{proof}

\begin{lemma}\label{split}
Equation~\eqref{Frob} has a solution basis. The field it generates is Galois with group acting by $B\mapsto Bg$, $g\in\GL_s(\FF_p)$. On this cover $B$ is horizontal and
\begin{equation}\label{cost}
 \frac{\Delta(B)}{d(Z)}\le\frac{s^2h(Z)}{p-1}.
\end{equation}
\end{lemma}
\begin{proof}
Put $M=Z^{-1}$. In the equations $u_i^p=(Mu)_i$ the leading monomials for a degree order are pairwise coprime. Division thus gives the $p^s$ monomials of individual degrees below $p$ as a basis of the quotient. The Jacobian $-M$ is invertible, so there are $p^s$ distinct separable solutions over the algebraic closure. They form an $\FF_p$-space. A shortest linear dependence among basis vectors over the algebraic closure, normalized to have one coefficient $1$, can be raised to the $p$th power and multiplied by $Z$. Subtraction forces all coefficients into $\FF_p$. This proves invertibility and the Galois assertion. Differentiating gives $B'=(A/q)B$. For the cover map $\pi$, the identity $B^{[p]}=MB$ gives $(p-1)D_B\le\pi^*D_M$, which proves \eqref{cost}.
\end{proof}

Even for $Y'=0$ in rank two the choice of $Z$ matters. The identity gives degree one. For $Z=I+x^p E_{12}$ a solution is $I+uE_{12}$ with $u-u^p=x^p$. Replacing $u$ by $u+x$ gives right side $x$. A rational Artin--Schreier difference cannot have a simple pole at infinity, so the degree is $p$.

\begin{proposition}\label{reverse}
An algebraic system has $R_p\gg1$ for all sufficiently large good $p$, and $\mu_p\ll p$ along infinitely many good primes.
\end{proposition}
\begin{proof}
Choose a fixed geometrically connected Galois cover on which a fundamental matrix $V$ exists. Its conjugates are $Vg$ with constant $g$, by differentiation. Define the cover, the actions, the matrices and the constants over one number field after a finite extension. Away from finitely many primes they reduce with the same degree $d$ and genus, and $\Delta(V)$ is uniformly bounded. Indeed one can spread out the smooth projective curve, the finite map and its distinct automorphisms, and bound the poles by the closures of a fixed divisor after discarding the vertical components. The reduced basis also shows that all sufficiently large primes are good, since $\partial_x^p$ vanishes on a separable extension.

Choose $Q$ through arbitrarily large powers of $p$ over which all reduced data are defined. Then $H=V(V^{[Q]})^{-1}$ is Galois invariant, horizontal, and has height $O(Q)$ uniformly in $p$. At rational points of the cover away from the poles of $V,V^{-1}$ and the excluded fibres, its value is $I_s$. The Hasse--Weil bound on a curve of genus $g$ gives at least $Q+1-2g\sqrt Q-O(1)$ such points. Each fibre contributes at most $d$, proving the return bound. Finally take rational primes splitting completely in a normal field of definition, an infinite set by Chebotarev. Now $Z=V(V^{[p]})^{-1}$ descends, has height $O(p)$ and admits $B=V$ of degree at most $d<p$.
\end{proof}

\section{Local exponents and bounded poles}
\begin{lemma}\label{log}
Under \eqref{weight}, at each singular point including infinity the system admits a fixed meromorphic change of frame to
\[
 t\,\partial_t V=C(t)V,\qquad C(t)\ \text{regular at }0,
 \qquad \operatorname{Spec} C(0)\subset\Q .
\]
Here $t=x-a$ or $1/x$. The changes can be taken over a finite number field extension and reduced outside a fixed finite set.
\end{lemma}
\begin{proof}
Write $D=t\partial_t$ and $T=\nabla_D$. Choose a rational vector $v$ for which $v,Tv,\ldots,T^{s-1}v$ form a basis. Prescribing successive Taylor coefficients at an ordinary point where $D$ is nonzero makes the values the coordinate vectors. Write $T^sv=\sum_{j<s}c_jT^jv$. If any $c_j$ has a pole, put
\[
 m/b=\max_{j<s}\frac{-\operatorname{ord}_t c_j}{s-j}>0
\]
in lowest terms. In the basis $w^{mj}T^jv$ with $t=w^b$, the leading polar part of $T-D$ is $w^{-m}C_*$ with a companion matrix having unit shifts and at least one nonzero last-column entry. Thus $C_*$ is not nilpotent. The differentiated basis factors add only constants.

For large good $p$, the horizontal frame of Lemma~\ref{easy} gives $T^p=T$, since $D=(w/b)\partial_w$ has $D^p=D$. Applying the two sides to constant coordinate vectors and taking the term of order $-mp$ gives $C_*^p=0$. This contradicts preservation of a nonzero nonleading characteristic coefficient. The unramified cyclic basis therefore gives a logarithmic lattice. Reduction on its fibre gives $C(0)^p=C(0)$ in characteristic $p$.

In a fixed normal field of definition, the eigenvalues at every place over a good prime thus reduce to $\FF_p$. The same holds for all their conjugates because all places were included. Outside finitely many primes this forces complete splitting in the splitting field of each minimal polynomial. A nontrivial splitting field would have a positive density of nonsplit primes by Chebotarev, impossible under \eqref{weight} by partial summation. Hence the exponents are rational.
\end{proof}

\begin{lemma}\label{poles}
Consider reductions along a sequence of good primes tending to infinity. Extend the algebraically closed constants arbitrarily to an algebraically closed field $\Omega$. On a separable cover of degree $d=o(p)$ let a horizontal column have common pole degree $o(p)$. Its poles are bounded by the pullback of a fixed divisor on the line. The same conclusion holds in a companion system when only the first component has pole degree $o(p)$.
\end{lemma}
\begin{proof}
At a point of ramification index $e\le d<p$ use a completed local coordinate $w$ with $t=w^e$. In the companion case each $x$-derivative decreases order by at most $e$, so the orders of the first $s$ jets are bounded below by $-o(p)-O(e)$. Passing to a fixed logarithmic frame costs $O(e)$ more. For a nonzero column let $\nu$ be the least component order there. If $\nu<0$, comparison of the initial coefficient in the $w\partial_w$ equation gives
\[
 \nu\equiv e\lambda\pmod p
\]
for a fixed rational exponent $\lambda$. After clearing the fixed denominator, the difference has absolute value $o(p)$, hence is zero. Away from the finite singular set one uses the original frame and exponent zero. At the remaining points, returning to the original frame costs only $O(e)$. This gives the asserted divisor bound. The proof also applies to a fixed direct sum or tensor power of endomorphism systems, whose logarithmic exponents are sums of differences of the original exponents.
\end{proof}

\section{Descending a bounded orbit of projections}
The next proposition allows the covering degree to grow without a bound in terms of $p$. Its pole hypothesis is an average over the degree.
\begin{proposition}\label{transfer}
Assume \eqref{weight}. Suppose that along an unbounded sequence of good primes some reduction has a horizontal basis $V$ on a geometric Galois cover
\[
 E=\Omega(x,V),\qquad d=[E:\Omega(x)],\qquad p\nmid d,
 \qquad \sigma V=Vg_\sigma,\quad g_\sigma\in\GL_s(\Omega)
\]
with $\Omega$ algebraically closed of characteristic $p$. If $\Delta(V)/d=o(p)$, the original system is algebraic.
\end{proposition}
\begin{proof}
\emph{Bounded orbit.} We use the prime-to-characteristic form of Jordan's theorem. For clarity, one can reduce it to the complex theorem as follows. The equations for a faithful representation of a given finite group $G$ in dimension $s$ use finitely many polynomial identities and inequations, so a representation over $\Omega$ specializes to one over a finite field. Lift to its unramified complete discrete valuation ring. If the matrices $B_g$ are arbitrary lifts from level $p^a$ to level $p^{a+1}$, the errors
\[
 c(g,h)=p^{-a}(B_gB_hB_{gh}^{-1}-I)\bmod p
\]
satisfy $c(g,h)+c(gh,k)=g\cdot c(h,k)+c(g,hk)$ by associativity, with conjugation action. Averaging over $k$ gives $c(g,h)=b_g+g\cdot b_h-b_{gh}$, with $b_g$ the average of $c(g,k)$. Left multiplication by $I-p^a b_g$ corrects the lifts. The limiting matrices remain faithful, and their finitely generated characteristic-zero field embeds in $\C$. Jordan's theorem now gives an abelian subgroup of index at most $J_s$ depending only on $s$.

The matrices $g_\sigma$ give a faithful representation. Diagonalize the abelian subgroup simultaneously and take the resulting ordered tuple of $s$ rank-one coordinate projections. Its conjugacy orbit has size $r\le J_s$. Write the orbit as $P^1,\dots,P^r$ and put
\[
 U^a=(VP_i^aV^{-1})_{i=1}^s,\qquad
 T_j=\sum_{a=1}^r (U^a)^{\otimes j},\qquad 1\le j\le r .
\]
The Galois group permutes these tuples. Thus $T_j$ is rational on the line and horizontal for the tensor connection induced by $qU'=AU-UA$ in each component. Pulling back to the cover gives
\[
 \Delta_{\mathbb P^1}(T_j)\le j(s+1)\Delta(V)/d=o(p).
\]
Fix $r$ along a subsequence. Lemma~\ref{poles} applied \emph{on the line} bounds the degrees of all these tensors uniformly.

\emph{Lifting.} Consider the following finite system of equations over $K$. Write each tensor entry as a quotient of polynomials of the bounded degrees just obtained. Impose the horizontal equations after clearing denominators and comparing coefficients. Choose an unknown ordinary point $a$ where every denominator is nonzero. Introduce $r$ tuples $P^b$ of matrices satisfying, in each tuple,
\[
 P_i^2=P_i,\qquad \tr P_i=1,\qquad P_iP_l=0\ (i\ne l),\qquad
 \sum_iP_i=I_s .
\]
Require $T_j(a)=\sum_b(P^b)^{\otimes j}$. Inequations are expressed by adjoining inverses. Each relevant reduction has a solution by evaluating all tuples $U^b$ over a common point above a suitable $a$. If there were no characteristic-zero solution, a Nullstellensatz identity for $1$ would survive outside finitely many primes after clearing denominators. We obtain a solution over a fixed number field.

Let $Y_a$ be normalized at this point. Uniqueness of formal solutions in characteristic zero identifies the rational $T_j$ with the moments of the tuples $(Y_aP_i^bY_a^{-1})_i$. Taking the same scalar coordinate in every slot gives the first $r$ power sums of the corresponding $r$ entries. Newton's identities give a monic polynomial over the rational function field for each entry, even when tuples coincide. A single tuple therefore yields a complete decomposition into horizontal lines on a fixed finite cover.

\emph{The rank-one step.} Pass to a smooth open curve of that cover on which the line bundles and their connections are regular. All the data spread out over a number field outside finitely many primes. At every remaining place over each good prime, the original horizontal basis from Lemma~\ref{easy} trivializes the pullback generically. Each horizontal summand thus has zero $p$-curvature, first generically and hence everywhere on the open curve. Bost's theorem for $\mathbb G_m$ with the weighted exception allowed in \cite[p.~189]{Bost} trivializes each line on a finite cover. Here we use the full set $\Good$, including primes outside the chosen subsequence. Taking a common cover proves algebraicity.
\end{proof}

If $\mu_p=o(p^2)$ along a subsequence, Lemma~\ref{split} gives $\Delta(B)/d(Z)=o(p)$. Proposition~\ref{transfer} proves \textup{(iii)} $\Rightarrow$ \textup{(i)}. Combined with Proposition~\ref{reverse}, this proves the assertions about $\mu_p$, since failure of an eventual positive lower bound for $\mu_p/p^2$ would give such a subsequence.

\section{From many returns to a small cover}
We prove \textup{(ii)} $\Rightarrow$ \textup{(i)}. Since $R_p\le1$, we may take primes tending to infinity and choose witnesses attaining at least half the supremum along a subsequence with
\[
 \delta=\frac{r_Q(H)}{Q+h(H)},\qquad \sqrt p\,\delta\longrightarrow\infty .
\]
A single scalar relation will supply all $s$ independent columns.

\subsection{A relation with parameters}
First put the fixed system in companion form. For a row $u$ set $N(u)=u'+uA/q$. Prescribe its initial jets so that the matrix $S$ of rows $u,Nu,\ldots,N^{s-1}u$ equals $I_s$ at zero. For the reduced witnesses use
\[
 S(x)H(x)S(x^Q)^{-1}.
\]
In the last factor only the variable is replaced. That factor has derivative zero, and at a return point $a\in\FF_Q$ it equals $S(a)^{-1}$ wherever defined. We lose $O(1)$ points and the height becomes $O(Q+h(H))$. The transformed witnesses still satisfy the limit above. Rename the data $q,A,H,\delta$ and write $h=h(H)$, $r=r_Q(H)$.

Take independent variables $b=(b_1,\ldots,b_s)^t$, and let $f=(Hb)_1$. Its height in $x$ over $k(b)$ is at most $sh$. Set
\[
 M=\lceil32(s+1)/\delta\rceil,\quad T=mM^2,\quad
 L=\lfloor M^2/4\rfloor,\quad m=\max(1,\deg q,\max_{i,j}\deg A_{ij}).
\]
Then $M^2=o(p)$ and $M^3=o(Q)$ since $Q\ge p^2$. On the variables $x,z,V_1,\dots,V_s$ put
\[
 \mathcal D=q\partial_x+\sum_i(AV)_i\partial_{V_i}.
\]
Over $k(b)$ seek a nonzero polynomial
\[
 F=\sum_{i,j=0}^M c_{ij}(x)(z-x)^i V_1^j,\qquad \deg c_{ij}\le T,
\]
such that $\mathcal D^\ell F$ vanishes identically at $z=x,V=b$ for $0\le\ell<L$. Expanding in $z-x$, each step increases the degree in $x$ of each coefficient by at most $m$. Thus at most $L(T+mL+1)$ linear conditions are imposed on $(M+1)^2(T+1)$ unknowns, which suffices.

At $z=x^Q,V=Hb$ the operator becomes $q\partial_x$. At each return point the substituted function vanishes to order at least $L$ because $L<p$ and $q$ is a unit there. Its numerator has degree at most $T+M(Q+sh)$. Since $L\ge M^2/8$ and $T=o(Q)$, we have $Lr>T+M(Q+sh)$. Consequently
\[
 F(x,x^Q,f)=0
\]
where $F$ is now viewed as a polynomial in $x,z,y$ with $y=V_1$.

\subsection{Recovering the differential equation}
Choose an irreducible factor $P\in k(b)[x,z,y]$ vanishing under this substitution. Then
\[
 \deg_x P\le D_0=T+M,\qquad 1\le\deg_yP\le M<p.
\]
Indeed, a nonzero polynomial in $x,z$ of $x$-degree below $Q$ stays nonzero at $z=x^Q$ by disjointness of the exponent intervals. Moreover $W=P_y$ stays nonzero at $(x,x^Q,f)$, since $\Res_y(P,W)$ is nonzero and has $x$-degree at most $2MD_0<Q$.

Over $k_0=k(b,z)$ let $y$ be a root of $P$, treating $b,z$ as constants for $\partial_x$. Implicit differentiation gives $y^{(i)}=R_i/W^{2i-1}$ for $i\ge1$, where $R_1=-P_x$ and
\[
 R_{i+1}=(R_{i,x}W-R_{i,y}P_x)W-(2i-1)R_i(W_xW-W_yP_x).
\]
The bidegrees in $x,y$ are bounded by $(2i-1)(D_0,M)$. Clear the denominators in the scalar companion equation evaluated at $y$, including $W^{2s-1}$. Its residual $G$ has bidegree $(O(D_0),O(M))$. If $P$ did not divide $G$, their resultant in $y$ would be nonzero with $x$-degree $O(M^3)<Q$. It vanishes at $z=x^Q$ because $f$ solves the equation and $(x^Q)'=0$. This contradiction proves that $y$ solves the equation before specialization.

Now differentiate with respect to the parameters. In the finite separable extension $k_0(x,y)$ the derivations $\partial_{b_j}$ and $\partial_x$ commute, since their commutator vanishes on the base. Hence
\[
 g_j=\partial_{b_j}y=-P_{b_j}/P_y
\]
solves the same equation. The columns of jets $(g_j,\ldots,g_j^{(s-1)})^t$ form an invertible matrix $V$. Indeed the specialization is defined on
\[
 \big(k(b)[x,z,y]/(P)\big)[1/W]
\]
and commutes with both derivations there. It takes $V$ to $H$, which is invertible. This use of parameter derivatives precedes extension of the constant field to its algebraic closure.

\subsection{Two pole estimates and normality}
Extend constants to $\Omega=\overline{k_0}$ and factor $P$ over $\Omega[x,y]$. Its coefficients as a polynomial in $y$ are coprime over $k_0[x]$ and remain so. Its factors $P_i$ are distinct and have positive $y$-degrees $d_i$ with $\sum d_i\le M$. On each branch $E_i=\Omega(x,y_i)$ the matrix $V$ remains invertible. The total pole degree of $y_i$ equals $\deg_x P_i$, by computing the degree of the map to the $y$-line, with both values zero for a constant root.

First, $\deg_x P_i\le D_0=o(p)$. Lemma~\ref{poles} in companion form yields $\Delta(y_i)\ll d_i$. Summing over the branches gives $\deg_x P\ll M$ in the original polynomial. Second, $P_{b_j}$ and $P_y$ consequently have bidegrees $(O(M),O(M))$. Evaluated on a branch, each has poles bounded by
\[
 O(M)(x)_\infty+O(M)(y_i)_\infty ,
\]
of degree $O(Md_i)$. Thus $\Delta(g_j)\ll Md_i=o(p)$ there. Applying Lemma~\ref{poles} again gives $\Delta(V)\ll d_i$. Estimating the parameter derivatives directly from $D_0$ would have cost $O(M^3)$, which need not be $o(p)$.

On any one branch pass to the subfield $E=\Omega(x,V)$. Its degree $d\le M$ and $\Delta_E(V)\ll d$ follow by pullback of divisors. For any conjugate embedding $\sigma$, in the compositum $E\,\sigma E$ we have
\[
 (V^{-1}\sigma V)'=0,\qquad
 \Delta_{E\,\sigma E}(V^{-1}\sigma V)\ll d^2=o(p).
\]
Indeed each of the two pullbacks has relative degree at most $d$. In a one-variable function field $L$ finite separable over $\Omega(x)$ the kernel of $\partial_x$ is $L^p$. Comparing degrees over $\Omega(x^p)$ gives $[L:L^p]=p$, and $1,x,\ldots,x^{p-1}$ form a basis. A nonconstant $p$th power has pole degree at least $p$. Hence $\sigma V=Vg_\sigma$ for a constant matrix and $\sigma E=E$. This is a Galois cover of degree $d<p$ satisfying Proposition~\ref{transfer}. That proposition, followed by the inverse companion transformation, proves algebraicity and completes Theorem~\ref{main}.

\section{A genus-two example and the remaining question}
Consider the smooth projective curve $y^2=x(x^2-1)(x^2-4)$ and
the connection on its trivial rank-two bundle
\[
 du=w\,dx/y,\qquad dw=xu\,dx/y .
\]
The two differentials are holomorphic. On any finite cover of smooth
complete curves, a meromorphic solution with maximum pole order
$e>0$ at a point would give order $e+1$ on the left in at least one
equation, while the right has pole order at most $e$. Both components
must therefore be constant and then zero.

\newpage
\begin{proposition}\label{example}
Let $A_0=1$, $A_1=-36$ and for $j\ge1$ set
\[
 A_{j+1}=(4-40(j+1)^2)A_j-
               9j(j+1)(4j+1)(4j+3)A_{j-1}.
\]
For every prime $p\ge7$, the displayed genus-two connection has zero $p$-curvature if and only if $p\mid A_{\lfloor p/4\rfloor}$.
\end{proposition}
\begin{proof}
Set $t=x^2$, $Q=(t-1)(t-4)$. Elimination with $u=U(t)$ gives
$LU=U$, where $L=4tQ\partial^2+(3Q+2tQ')\partial$ and
$\partial=d/dt$. This transformation is a separable pullback and
an invertible change of frame at the generic point for $p\ge7$.
The scalar equation has no nonzero algebraic solution in characteristic
zero by the pole argument.

Work over $k=\overline{\mathbb F}_p$ and write $r$ for the representative
of $-3/4$ in $\{0,\dots,p-1\}$. On $k(t)$ over $k(t^p)$ use the basis
$t^{r+1-p},\dots,t^r$. Replacing $3$ by $-4r$ in $L$ gives $L_r$ and
\[
 L_rt^j=16j(j-1-r)t^{j-1}-20j(j-r-1/2)t^j+4j(j-r)t^{j+1}.
\]
After quotienting out the constants there are two tridiagonal blocks
with nonzero internal off-diagonal entries. Write $H,G$ for their
characteristic polynomials in increasing order of size. Eigenvectors
at eigenvalue one lift uniquely from the quotient by constants, and
each block contributes at most one independent vector.

Under $t\mapsto4/t$ the parameter becomes $p-1-r$ and the two blocks
are exchanged. We can thus take $r=n=\min(r,p-1-r)=\lfloor p/4\rfloor$.
Put $t=5/2+c(v+v^{-1})$, $c=3/4$ and $\Theta=v\,d/dv$.
Since $(\Theta t)^2=Q$, we obtain
\[
 L_n v^j=4cj(j+n)v^{j-1}+10j^2v^j+4cj(j-n)v^{j+1}.
\]
This is a scalar extension from $k(t^p)$ to $k(v^p)$, since
$t\notin k(v^p)$ and $[k(v):k(v^p)]=p$.
The span from $v^{-n}$ to $v^n$ is stable. Modulo constants it has
two identical halves. Symmetric combinations $v^j+v^{-j}$ are
polynomials of degree $j$ in $t$, so each half has characteristic
polynomial $H$. Comparing the full characteristic polynomial
$zHG$ with $zH^2$ times that of the quotient yields $H\mid G$.
In the positive half the successive leading determinants of $1-L_n$,
multiplied in size $j$ by $4^j$, obey the displayed recurrence since
$n(n+1)=-3/16$ in $k$. Thus $4^nH(1)=A_n$.

There are two independent horizontal solutions precisely when
$A_n=0$ in $k$. Indeed the block count is over the constant field.
For the first-order system its operator $\nabla_\partial$ on a
$2p$-dimensional constant-field space has $p$th power equal to the
curvature. If this vanishes, Jordan blocks have length at most $p$,
so there are at least two horizontal vectors. Conversely, two
constant-field independent horizontal vectors are independent over
$k(t)$ by differentiating a shortest relation, and curvature kills
both. This proves the equivalence.
\end{proof}

For example $p=19$ gives $H(1)\ne0$ and $G(1)=0$. The one rational horizontal direction in this reduction is insufficient for vanishing curvature.

Take the companion system for $LU=U$ in the variable $t-2$, so the origin is ordinary. If
\[
 \sum_{\substack{p\ge7\ {\rm prime}\\ p\nmid A_{\lfloor p/4\rfloor}}}
 \frac{\log p}{p}<\infty ,
\]
then Theorem~\ref{main} forces $R_p\ll p^{-1/2}$ and $\mu_p\asymp p^2$ at all sufficiently large primes dividing the indicated term. This follows from the absence of algebraic solutions and the exact characterization of good primes. The divergence of this series is a separate question. In general, to deduce algebraicity from \eqref{weight} by the present method one must still obtain either unbounded $\sqrt p\,R_p$ or a sequence with $\mu_p/p^2\to0$. The explicit constructions of Lemma~\ref{easy} yield neither improvement.

\section*{Reproducibility}
The \texttt{anc/} directory contains Python programs, instructions and
a run log. The programs check the opening example over $\FF_{25}$
and compare the recurrence in Proposition~\ref{example} with computations
of the two tridiagonal blocks and the full operator in finite characteristic.
These finite checks do not settle the convergence question or W.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He asked for an independent proof strategy for the weighted exceptional set problem and selected the square-root equation to illustrate both criteria.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof review, verification programs, computations and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}